\documentclass[a4paper,11pt]{article}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,array,tabularx,fancyhdr}
\usepackage{xcolor}
\definecolor{navy}{RGB}{26,55,78}
\usepackage[colorlinks=true,linkcolor=navy,urlcolor=navy,citecolor=navy,
 pdftitle={Wilson links and local flavor currents in a six-flavor continuum limit},
 pdfauthor={Luka Buttigan}]{hyperref}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\bpsi}{\bar\psi}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\src}[2]{\href{https://github.com/yang-mills-group/OpenAI-QCD-20261104/blob/53f81cafe5cb9cd18cd0d5b49b8364cce50a0fe7/proof/YM/#1.lean}{\code{#2}}}
\newcommand{\portal}{\href{https://doi.org/10.5281/zenodo.25452126}{\texttt{10.5281/zenodo.25452126}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{prop}[theorem]{Proposition}

\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\bfseries\fontsize{19}{22}\selectfont
 Wilson links and local flavor currents\\
 in a six-flavor continuum limit\par}
\medskip
{\large Luka Buttigan\par}
\smallskip
\href{mailto:luka.buttigan@outlook.com}{\texttt{luka.buttigan@outlook.com}}\\[3pt]
20 December 2026
\end{center}

\begin{abstract}
A Wilson quark has an exactly conserved flavor current on
a link. The local vector field in a recent construction of
massive QCD is defined at a site. We show that the construction
can be carried out with a common continuum limit for the
two measurements. Six baryon correlations determine the
conversion matrix from the calibrated site basis. The
resulting flux gives the integer diagonal flavor charge of
every local field. For flavor-changing vector and axial
currents the site normalization also works on the corresponding
link at separated points. We give a mass-difference formula
and isolate a single local term in an integrated test with
an internal axial current. Its coefficient states exactly
what more would be needed to use the calibrated product
without a contact subtraction. The construction and the
estimates for an extra insertion are checked in Lean.
The identification of the currents and the Ward arguments
are analytical.
\end{abstract}

\section{Two measurements of one charge}

Consider a small surface surrounding a local insertion.
How much flavor charge flows through the surface?
On a Wilson lattice one can count the quark columns minus
the bars in the insertion. At nonzero lattice spacing this
counts the flux of a particular link operator. For a continuum
current obtained from a local bilinear the answer also
depends on the normalization of that field.

The question matters in the six-flavor construction of
OpenAI \cite{archive}. Its continuum identities include
the divergence of a current at a point separated from all
other insertions. The Yang--Mills Group \cite{group} asks
how to pass a flavor Ward identity through a contact, with
a specified operator inside the surface. The role of the
contact in fixing a normalization is familiar in lattice QCD
\cite{boch,aoki,della,precise}. Here we work on the particular
choice of limits in the construction. All six determinants
remain in the measure.

Our starting point is the archived proof at revision
\code{53f81ca}. We strengthen an intermediate choice of
estimates before taking the limit. The result is existential.
We do not infer a new property of every solution of the
original final statement. The distinction is important
because uniform control of a specified list of local fields
need not cover an additional stencil.

\paragraph{The main result in words.}
For a diagonal vector current one can start with the
unrenormalized link, take its continuum limit, and perform
the charge measurement with any fixed local insertion.
One can also replace the link by its on-site gamma bilinear
in the same engineering units. A finite matrix converts
from the calibrated basis in the construction. There is
no reason to set that matrix to the identity.
An earlier calculation \cite{charges} fixed the units of
a continuum flux on low fields. The new step is the passage
from the microscopic link to the continuum on the same
configurations and with the same external fields. This
gives the linear action on higher composites directly.

For a flavor change the current has a mass term in its
divergence. An axial variation has a Wilson term as well.
Section~\ref{s:broken} treats the separated fields.
Section~\ref{s:contact} treats one integrated product
and specifies its local subtraction. We keep the unknown
absolute conversion of these broken currents explicit.

\section{Operators and statements}\label{s:notation}

Let $a$ be the physical lattice spacing, tending to zero
on the selected increasing tori. Use the physical spinor
convention with diagonal $4+m_i^0$, where $m_i^0$ is
dimensionless. The spin boundary sign is included in
the transporter $U$ on the forward bond $x\to y=x+\hat\mu$.
For Hermitian Euclidean Clifford matrices put
$P_\mu^\pm=(1\pm\gamma_\mu)/2$. The Wilson matrix is
\[
  D_i=(4+m_i^0)I-\sum_{\mu=1}^4
              (P_\mu^-T_\mu+P_\mu^+T_\mu^\dagger),
\]
where $T_\mu$ is the forward covariant shift. The
expectation $\omega_a$ is the common normalized integral
with Wilson plaquette weight and the six Grassmann
densities $\exp(-\bpsi_iD_i\psi_i)$. Spinors are
antiperiodic in all four directions. The seams are those
of the archived \src{Massive/Finite/Core}{regulator}.

Let $X=V,A$ and put $M_V=1$, $M_A=\gamma_5$.
Define the unscaled site and link operators
\begin{align}
  B^X_{ij,\mu}(x)&=\bpsi_i(x)\gamma_\mu M_X\psi_j(x),\nonumber\\
  L^X_{ij,\mu}(x)&=\bpsi_i(x)P_\mu^-U M_X\psi_j(y)
     -\bpsi_i(y)P_\mu^+U^\dagger M_X\psi_j(x).
 \label{eq:link}
\end{align}
The position of $M_X$ in the second line is part of
the definition. The sign of $L^V$ makes a quark column
carry positive outward charge. The site expression with
this sign is $-B^V$. For $X=A$ the second line is the
link term obtained by making the local variation on
the column side of the Wilson operator. Its breaking
term will be given in full.

Write $S$ for the limiting ordered correlations, $W_d$
for the space of fields through horizon $d$ (engineering
dimension $d/2$) and $Q_i$ for the integer generator
of the specified flavor circle. A column of flavor $i$
contributes $+1$, a bar contributes $-1$. The word
\emph{calibrated} refers to the mixing in
\src{Massive/Target/Calibration}{Calibration.physical}.
The label convention \code{none} is the point convention.
With the directional convention of
\src{Massive/Target/Physics}{MassFields}, denote the
calibrated continuum vectors by $V_{ij,\mu},A_{ij,\mu}$.
Use $S_{ij},P_{ij}$ for the scalar and pseudoscalar fields
before the last density rescalings. Distinguish $S_{ij}$
from the hierarchy $S$.

An arrow between a lattice and a continuum field will mean
convergence in ordered correlations against arbitrary fixed
calibrated spectators, uniformly on compact sets of mutually
distinct physical positions. The anchor of a link is its
initial site. All list lengths and label horizons are fixed
before the limit. Finite linear combinations are allowed.

\begin{theorem}[Diagonal charge]\label{t:main}
For every tolerance $\epsilon>0$ and all sufficiently
large reference parameters $\beta_{\rm ref}$, one can
choose a sequence, calibration, fields and vacuum
family satisfying the full target of \cite{archive}
and the following properties. For the six diagonal vector
currents there is a unique invertible real matrix $C$
such that
\begin{equation}
 a^{-3}L^V_{ii,\mu}\ \longrightarrow\ J_{i,\mu},\qquad
 -a^{-3}B^V_{ii,\mu}\ \longrightarrow\ J_{i,\mu},\qquad
 J_{i,\mu}=-\sum_h V_{hh,\mu} C_{hi} .
 \label{eq:main}
\end{equation}
If $\chi$ is smooth and compactly supported, one near $x$
and zero in neighborhoods of all the other insertions $O$,
then for every local field $F$
\begin{equation}
 -\sum_\mu\int\partial_\mu\chi(z)
      S(J_{i,\mu}(z),F(x),O)\dd^4z=S((Q_i F)(x),O).
 \label{eq:ward}
\end{equation}
The same identity holds for any finite sum of fields at
the puncture. It holds in the limiting ensemble.
\end{theorem}

For example, the right side for $\bpsi_j H\psi_k$ in any
of the prescribed bilinear normalizations is
$(\delta_{ik}-\delta_{ij})$ times the original correlation.
For a baryon with three columns of flavor $g$, the factor
is $3\delta_{ig}$. The first set of charges alone would
leave a common baryon shift undetected.

\begin{theorem}[A common site and link normalization]\label{t:relative}
For $i\ne j$ let $z^X_{ij}(a)$ be the actual scalar
coefficient multiplying the bare on-site blade
$B^X_{ij,\mu}$ in its directional calibration.
This coefficient includes the engineering powers of $a$.
For $X=V,A$,
\begin{equation}
      -z^X_{ij}(a)L^X_{ij,\mu}\ \longrightarrow\
       \begin{cases}
           V_{ij,\mu},& X=V,\\
           A_{ij,\mu},& X=A .
       \end{cases}
 \label{eq:relative}
\end{equation}
No claim that $a^3 z^X_{ij}(a)$ tends to one is needed.
\end{theorem}

We first prove the common estimate and then the two
theorems. The proofs use the archived estimates on
the selected trajectory. In particular neither theorem
follows by expanding a Wilson line on a smooth classical
gauge field.

\section{Keeping an extra observable in the construction}\label{s:formal}

\subsection{The estimate}
Let $P_{d,a}(y;x)$ denote a calibrated point insertion at
$x$ with label $y$. Its unmixed coefficient is
$M_{d,a}y$, where $M_{d,a}$ is the invertible mixing
matrix at \code{none}. For the moment take $X$ to be
one of the elementary two-letter stencils in a link,
with its two spin and flavor indices specified.
Write $\pi_6 X$ for its degree-six Taylor reading
on the bare lattice. In particular at the zero gauge
background this is obtained by bringing the two spinors
to the anchor. Put
\[
                        w_d(a)=a^{-d/2-1/32}.
\]

\begin{prop}[Retained estimates]\label{p:raw}
On one choice satisfying all the conclusions of
\cite{archive}, for each elementary $X$ there are raw
labels $y_a$ of horizon six such that the following hold.
\begin{enumerate}
\item In every coefficient with two spin letters and
no gauge variable, $M_{6,a}y_a$ tends to $\pi_6 X$.
\item The difference
\[
          w_6(a)\left(X-P_{6,a}(y_a;\cdot)\right)
\]
has a centered reflected bound tending to zero at
each sufficiently fine fixed stopping scale. In
particular its correlation with any fixed list of
calibrated spectators tends uniformly to zero at each
positive minimum physical separation.
\item In a fixed finite-dimensional norm on the labels,
$\norm{M_{6,a}}\le K w_6(a)$ eventually, with $K$ fixed.
The same power bound holds for every fixed horizon $d$
with $w_d(a)$ and its own constant.
\end{enumerate}
The labels are chosen before the positions, stopping
scale and exterior list. The corresponding statements
hold for fixed finite linear combinations of the stencils.
\end{prop}

The formulas checked in Lean are given precisely in
Appendix~\ref{s:files}. We explain the argument, including
the estimate that controls the microscopic coefficients.
Controlling only the separated error in part 2 would
allow a free overall factor in comparing two discretizations.

\subsection{One common choice of scales}
The extra hypothesis for an insertion in the source is
\src{Dart/Book}{PlaneG.Asset}. It expresses gauge
invariance and a fixed polynomial representation, with
homogeneous spin degree, for all reflected versions.
To verify it, transport a bar and a column back to their
common root along two finite walks. Sum their color
there. Under a gauge rotation $g$ the contraction
is unchanged by
$\sum_c\bar g_{ci}g_{cj}=\delta_{ij}$.
The spin degree is two. The formal proof uses
\src{Elms/Arbor}{stripe} and \src{Elms/Leaf}{burnish}
including their antiperiodic signs, with the reflection
closure in \src{Elms/Carpet}{Gallery.spoke}.
Choose one walk empty and the other a positive step in
either ordering. There are $4\cdot 2\cdot24^2=4608$
possibilities. Their linear combinations include both
links in \eqref{eq:link}.

Each horizon in the original construction already has
a finite list of requests for estimates. Each request
has a size threshold $M$ and constants $D\ge1,J\ge0$.
In the terminology of \src{Dart/Coil}{Arrangement}
a common graph bound with constant $Z\ge0$ must satisfy
\begin{equation}
                      (J+2ZD)\exp(324)\le DV .
 \label{eq:budget}
\end{equation}
Here $V$ is the available bound at the stage in
question. The graph estimate is the same at a fixed
horizon. Its two requirements depending on the request
are the size threshold and \eqref{eq:budget}.
For extra requests $M_i,D_i,J_i$, replace the old
thresholds by
\[
                   M+\sum_i M_i,\qquad J+D\sum_i J_i
\]
while keeping $D$. This strengthens the assumptions of
the original bound. For the new ones, divide by $D$
and use $J_i/D_i\le J_i$. A single enlarged request
then supplies all the extra inequalities. There is
always at least one original request, since the unit
is present at horizon zero.

The simultaneous choices in \src{Lust/Song}{grantsQ}
and \src{Lust/Matter}{portals} therefore still apply.
We also use the lower-bound freedom in
\src{Topaz/Fund}{commissioned} to require the coefficient
allowance $G_d(b)$ at stage $b$ to be at least its level
$b.\code{lo}$. The allowed levels eventually exceed every
fixed integer. Indeed the schedule eventually admits
horizon $2l$ for any $l$, which requires level at least
$l$. Hence the allowances at the last stages tend to
infinity. Both changes are made before producing the
fields and the common sequence.

\subsection{The last scale}
For clarity this paragraph explains the three powers of
the spacing used in Proposition~\ref{p:raw}.
Let $s$ be the spin degree of a probe, here two, $v>0$
the spin scaling in the source and $L=\log(a^{-1})$.
The probe presented to the scale estimate is $v^{-s}X$.
Its Taylor label $p$ satisfies the bare test
\src{Poised/Project}{ActionTest} through the chosen
horizon. This is the data selected in
\src{Dart/Lodge}{Asset.equity}. The taper is one in
the needed stencil neighborhood on all sufficiently large
tori. At horizon six each spinor contributes a leading
power $h^3$ of the Taylor variable and only its constant
spin profile can occur at total degree six. At zero
gauge input the link is the identity. Thus the
two-letter part of $p$ is the on-site bilinear in the
first assertion. In particular $P_\mu^-M_X-P_\mu^+M_X
=-\gamma_\mu M_X$.

The proof of \src{Differ/Angled}{awards} gives a
coefficient estimate in addition to the norm used in
the later existence proof. Retaining it through
\src{Dart/Need}{probing}, \src{Dart/Cost}{glued} and
\src{Dart/Estate}{holdings} gives labels $u_a$ with
\begin{equation}
    \mathcal W\big(v^{-s}p-M_{d,a}u_a\big)
                       \le \frac{D}{2G_d(b)} .
 \label{eq:price}
\end{equation}
The weighted coefficient sum $\mathcal W$ is
\src{Cardinal/Schools}{wealth}. By
\src{Poised/Laminas}{rank\_fee} the weight on a
monomial with no gauge variable and $s$ spin letters
is $v^s$. In particular \eqref{eq:price} bounds the
absolute difference of each such coefficient of
$p$ and $M_{d,a}(v^s u_a)$. This proves part 1.

The same $u_a$ gives a centered bound $E_a$ for
$v^{-s}X-P_{d,a}(u_a;\cdot)$ with
$\exp((d/2+1/16)L)E_a\to0$ at each sufficiently
fine fixed stop. The estimate \src{Dart/Gem}{faded}
gives $v^s\le\exp(L/32)$ eventually. Thus
\[
                w_d(a)v^s E_a\longrightarrow0.
\]
Use $y_a=v^s u_a$. The bound for $M_{d,a}$ in part 3
is \src{Dart/Width}{wax} with the same $L$.
The centered assertion uses \src{Dart/Roll}{FocusK},
which measures an insertion supported near a tile
center by a sum of reflection bounds. For each fixed
calibrated spectator there is a bounded price on the
other tiles by \src{Lust/Sans}{Cottage.pointsP}.
Taking a common sufficiently fine stopping scale,
\src{Dart/Palm}{oneK} bounds the joint moment by
the centered bound times the spectator prices.
The physical separation puts the anchors in distinct
tiles by \src{Pods/Atlases}{tide}. The tiling may
depend on the placements, but the bound is uniform.
Pulling all these estimates along the subsequence
chosen for the limiting fields preserves them. This
proves the stated estimates.

\section{Determination of the diagonal currents}\label{s:diag}

\subsection{Symmetries at horizon six}
At this horizon the raw gauge-invariant labels consist
of the identity and the undifferentiated color-contracted
bilinears. The horizon counts twice the engineering
dimension. A single curvature or curvature derivative
has zero color trace. Two curvatures cost eight units,
a derivative bilinear costs eight, and a baryon costs
nine. Color invariance of the two-letter sector allows
just a bar and a column contracted by the identity.
No free equation removes an undifferentiated bilinear.
Thus the free quotient and the raw space have the
same dimension. By \src{Massive/Target/Physics}{Bases.Content}
the physical space has that dimension too. At every
averaging convention the calibrated point map is
onto by \src{Massive/Target/Euclidean}{Fields.System},
so is an isomorphism here.

Under the independent coordinate flips the sixteen
ordered Clifford blades have the sixteen distinct
characters of subsets of the four axes. This follows
by conjugation on the individual gamma matrices.
A diagonal $L^V_{ii,\mu}$ is neutral, odd under charge
conjugation and fixed by the three flips transverse to
$\mu$. Indeed charge conjugation exchanges the two
summands in \eqref{eq:link}. The transverse flips
preserve the oriented bond and its anchor. On the raw
labels the flips leave only the empty blade and
$\gamma_\mu$. Charge conjugation removes the identity
and the neutral scalar bilinears. Hence only the
six diagonal vectors remain.

We can impose these symmetries on the estimate by
finite averaging. For flavor phases a finite set
of roots of unity distinguishes the finitely many
weights. The other symmetries transform each fixed
exterior list into a finite family of allowed lists.
The calibration intertwines the transformations by
\src{Massive/Target/Calibration}{Calibration.Mixing}.
The raw section on the bilinears is the specified
local bilinear itself by \code{SectionLaws.mesons}.
At a translated anchor the same assertion follows
from the common cylinder formula, with seam signs
cancelling in a site bilinear. Permutation of axes
makes the coefficient matrix independent of direction.

Let $\mathcal V_{h\mu,a}$ denote the calibrated point
representative of $-\bpsi_h\gamma_\mu\psi_h$ at
\code{none}, with limit $\mathcal V_{h\mu}$. We obtain
\begin{equation}
       a^{-3}L^V_{ii,\mu}
           =\sum_h \mathcal V_{h\mu,a}\,D_{hi}(a)+o(1).
 \label{eq:comparison}
\end{equation}
All $o(1)$ terms here and below refer to the stated
separated correlations. At this step there is
\emph{no} bound on $D(a)$. Looking instead at the
unmixed output coefficients in part 1 of
Proposition~\ref{p:raw} gives a second expression,
\begin{equation}
       a^{-3}L^V_{ii,\mu}
             =\sum_h (-a^{-3} B^V_{hh,\mu})\,R_{hi}(a)+o(1),
               \qquad R(a)\longrightarrow I .
 \label{eq:raw}
\end{equation}
One cannot discard $R(a)-I$ inside this formula until
the remaining factors are known to be bounded.

\subsection{Fixing a scale for the six experiments}

We use the following elementary observation several times.
If $m$ fields are linearly independent on a finite cap,
there is an invertible matrix of readings against $m$
fixed exterior tests. In fact the reflected two-point
pairing is positive definite at every positive separation.
For a nonzero field the positive-time squared norm is
a Laplace transform of a positive measure. Vanishing at
one time implies vanishing at all positive times, in
contradiction to detection. Equivalently one can use the
comparison in \code{Bases.Content} and the separated
convergence in \code{Bases.Comparison} to find a single
sufficiently short distance with an invertible Gram matrix.
The latter argument only needs that the comparison frame
maps onto the cap. Fix the tests after making this choice.

The most useful tests here are fluxes on six baryons.
For flavor $g$ choose three columns of that flavor with
one specified spin component and the alternating color
contraction. The result is a nonzero free field of
horizon nine. The color signs cancel the signs from
permuting the Grassmann letters, and there is no
equation of lower degree in that charge sector.
Use the baryon at zero and its reflected adjoint
at $e_4$ in the free theory. Its two-point reading
$d_g^0$ is positive. Take a radial smooth cutoff
equal to one on the quarter ball and zero beyond
the half ball.

The flux of the free current $-:\bpsi_h\gamma_\mu\psi_h:$
in this experiment is $3\delta_{gh}d_g^0$. To see
the sign and normalization use the free Dirac
kernel $D(z)=\gamma\cdot z/(2\pi^2|z|^4)$.
Contracting an enclosed column with the current
bar gives the positive sign, since the current
has the minus sign and the Wick reordering gives
another. On the unit sphere
$D(n)\gamma\cdot n=I/(2\pi^2)$. The other kernel
is regular across the interior. The divergence of
the product of the kernels with one gamma matrix
inserted is zero off the puncture by the two Dirac
equations. Integrating on a punctured ball and
shrinking the inner sphere therefore evaluates
the regular factor at the puncture. The sphere
area is $2\pi^2r^3$. For the baryon there are
three equal contributions and no other flavor
can contract with it. Smearing the sphere with
the derivative of the radial cutoff preserves the answer.

Write $\rho_j$ for the comparison radii of the
construction and $X_{j,d}$ for its free-to-physical
frames. Use the transported baryons at separation
$\rho_j$ and the rescaled cutoff. Use as current
columns $\rho_j^{-3}X_{j,6}$ applied to the six free
currents. The derivative of the cutoff contributes
$\rho_j^{-1}$ and the volume contributes $\rho_j^4$.
All powers cancel. The comparison is uniform on the
compact support of the gradient. Thus the six-by-six
flux matrix tends to $3\diag(d_g^0)$. At every
$j$ the chosen current columns form a basis of the
same six-dimensional space by equivariance.
Invertibility therefore also holds in the fixed
$\mathcal V$ basis for sufficiently large $j$.

Choose \emph{one} such $j$, with nonzero baryon
readings $d_g$. Keep it fixed while refining the
lattice. This order avoids any claim of uniform
conditioning of the moving bases.

\subsection{The lattice identity and the limit}
Take fixed calibrated lifts of the inner and outer
fields. A definite-weight inner field has a lift of
that weight by flavor equivariance and surjectivity.
Eventually each fixed stencil is inside the chosen
constant region of the test function.
Multiplying every column of flavor $i$ by
$\exp(t\chi(ax))$ and every bar by its inverse
preserves the Berezin volume. Equivalently, attach
$\exp(t(\chi(ax)-\chi(ay)))$ to a forward spin hop
and its inverse to the reverse. In a saturated
monomial the hop factors multiply to $\exp(tq_i)$
where $q_i$ is the enclosed charge. In the vacuum
they multiply to one. Differentiating gives the exact
finite identity
\begin{equation}
 -a^4\sum_{x,\mu} (D_\mu^+\chi)(ax)
    \omega_a(a^{-3} L^V_{ii,\mu}(x) F_a O_a)
                       =q_i\,\omega_a(F_a O_a),
 \label{eq:finite}
\end{equation}
with $D_\mu^+$ the forward difference divided by
$a$. This holds before gauge integration, including
on signed boundary bonds. It uses no independence
of the quarks after integrating the gauge field.

Let $H_a$ be the flux matrix in the six fixed
experiments with columns $\mathcal V_{h\mu,a}$.
It tends to the invertible $H$ just constructed by
separated convergence and Riemann summation.
The paired values $d_{g,a}$ tend to $d_g$.
The integrated error in \eqref{eq:comparison} is
$o(1)$ because its uniform bound is multiplied by a
fixed volume and a bounded gradient. Hence
\begin{equation}
        H_aD(a)=3\diag(d_{g,a})+o(1),\qquad
           D(a)\longrightarrow H^{-1}3\diag(d_g).
 \label{eq:solve}
\end{equation}
Only now can we take the limit of \eqref{eq:comparison}.
Inverting $R(a)$ in \eqref{eq:raw} gives the same
limit for the bare site vector. The proof never
multiplies an unquantified error by $D(a)$ before
bounding that matrix.

The directional point vectors $-V_{hh,\mu}$ form
another basis of the same space. For fixed $\mu$
the direction-dependent averaging rule is fixed
by all axis flips. The vector character is unique
for each diagonal blade, and the full point map at
this horizon is invertible. Axis permutations give
one common change of basis. Replacing the columns
of $H$ by the directional basis gives $C$ in
\eqref{eq:main} by the same formula
$C=H_{\rm dir}^{-1}3\diag(d_g)$. For reflection
perpendicular to the link, the Wilson adjoint reverses
Grassmann order and exchanges the two link terms,
so both the diagonal link and site vector have the
same negative adjoint sign. Conjugating and using
uniqueness shows that the coefficients are real.

Finally put any fixed inner field and exterior list
into \eqref{eq:finite}. The very same convergent
matrix works in every experiment. Its gradient
support avoids all collisions, so the Riemann limit
is \eqref{eq:ward}. Linearity covers all fields by
finite horizon exhaustion. This proves
Theorem~\ref{t:main}. The count on quark boundaries
in the Wilson expansion therefore coincides with
the linear flux on all fields, including those
having repeated spin and flavor multiplicities.

\section{Flavor changes and axial currents}\label{s:broken}

\subsection{Restoring the missing flip}
Fix $i\ne j$. The flavor character singles out the
ordered bilinear $\bpsi_i H\psi_j$. The sixteen
blade characters then separate all of its spin
components. At the point convention, let
$Z^X_{ij}(a)$ be the coefficient of $B^X_{ij,\mu}$
in its own calibration. It is scalar, nonzero at
every sufficiently fine cutoff and independent
of axis. By Proposition~\ref{p:raw},
\[
                      |Z^X_{ij}(a)|\le K w_6(a).
\]
The same bound holds for the directional $z^X_{ij}$.
Indeed $z^X_{ij}/Z^X_{ij}$ converges to a finite
nonzero number. Pair the two representatives with
one fixed calibrated exterior test detecting the
point field. Both limiting fields are nonzero and
span the same one-dimensional weight and flip space.
The ratio of the two bare readings equals the
ratio of coefficients. Its denominator is eventually
nonzero. This also accounts for the averaging
convention in the actual \code{MassFields}.

For the centered link
\[
             L^c_\mu(x)=\tfrac12\big(L_\mu(x)+L_\mu(x-\hat\mu)\big)
\]
we can use all four flips. Reflecting the positive
link parallel to itself moves its anchor and gives
a minus sign for the vector and a plus sign for the
axial link. This follows by interchanging $P^-,P^+$
and using the sign of $\gamma_5$ under a reflection.
The centered link thus transforms exactly like its
site blade under all flips about $x$. To match it,
apply the two symmetry-related estimates at anchor
$x$. The reflected estimate has its point term at
that same anchor. Its spin and gauge transformation
is the one dictated by the reflection. Projecting
on the charged blade leaves just a scalar coefficient
$r_a$ in front of $B^X_{ij,\mu}$. By the bare
coefficient assertion, $r_a\to-1$. The error multiplied
by $z^X_{ij}$ tends to zero by the preceding bound.
Consequently $-z^X_{ij}L^c_\mu$ has the required limit.

For the individual positive link the transverse flips
alone leave two possible blades. They are $1,\gamma_\mu$
in the vector case and $\gamma_5,\gamma_\mu\gamma_5$
in the axial case. After multiplying by $-z^X_{ij}$,
expand the match in the \emph{calibrated point} basis
of those two blades. Its coefficients $b_a$ may still
depend on $a$. Average this expansion with its translate
by $-\hat\mu$. The same $b_a$ now multiplies averaged
point fields. Test against two fixed exterior fields
giving an invertible limiting matrix on the two blades.
The averaged basis tends to the same invertible matrix
by separated convergence. Its left-hand side is
the centered link whose limit we have already found.
Solving shows that $b_a$ converges to the coordinates
of the target blade with no unwanted scalar component.
The unaveraged expansion now has the same limit.
This proves Theorem~\ref{t:relative}. No reflected
shift was discarded on the assumption that an
unbounded coordinate vector varies smoothly.

\subsection{A formula for the mass difference}
For $i\ne j$ let $S^0_{ij}=\bpsi_i\psi_j$ and
$P^0_{ij}=\bpsi_i\gamma_5\psi_j$.
Choose nonzero scalars $z^S_{ij}(a), z^P_{ij}(a)$
so that $z^S_{ij}S^0_{ij}\to S_{ij}$ and
$z^P_{ij}P^0_{ij}\to P_{ij}$. There is an
unambiguous way to do this. Use the horizon-six point
coefficients multiplied by the fixed conversion from
their continuum fields to the target fields.
The latter are specified at horizon eight, but belong
to $W_6$ by the \src{Massive/Target/Physics}{Signals.Pair}
filtration statements. The flip, flavor and nonzero
conditions put them on the two indicated lines.
A single detecting two-point ratio determines each
conversion. This procedure does not identify the
horizon-eight \emph{cutoff} representative with a
bare site multiple.

Let $c_{ij},b_{ij}$ be the unrescaled coefficients
of the construction, so that
\[
       \partial\cdot V_{ij}=c_{ij} S_{ij},\qquad
       \partial\cdot A_{ij}=b_{ij} P_{ij}.
\]
\begin{cor}\label{c:mass}
On this same sequence,
\begin{equation}
  \frac{m_i^0-m_j^0}{a}\frac{z^V_{ij}(a)}{z^S_{ij}(a)}
                                  \longrightarrow c_{ij}.
 \label{eq:mass}
\end{equation}
For $S^R_{ij}=c_{ij} S_{ij}/(m_i-m_j)$ with the
fitted masses $m_i$, the corresponding limit with
$z^{S,R}_{ij}=c_{ij} z^S_{ij}/(m_i-m_j)$ is
$m_i-m_j$.
\end{cor}
\begin{proof}
Vary $\psi_i$ by $\chi\psi_j$ and $\bpsi_j$ by
$-\chi\bpsi_i$, where $\chi$ is supported away
from every marked field. The finite Ward law gives
\[
 a^4\sum_{x,\mu} D_\mu^+\chi(ax)\,
     \omega_a(z^V_{ij} L^V_{ij,\mu}(x)O_a)
 =\frac{m_i^0-m_j^0}{a}\frac{z^V_{ij}}{z^S_{ij}}\,
     a^4\sum_x\chi(ax)\omega_a(z^S_{ij}S^0_{ij}(x) O_a).
\]
The left side tends to the divergence pairing by
Theorem~\ref{t:relative}. Choose a detecting spectator
and a small smooth bump for which the limiting scalar
pairing on the right is nonzero. Division proves
\eqref{eq:mass}. The second assertion follows by
substitution and the nonzero mass differences.
\end{proof}
This gives a conversion between bare differences and
the specified current prescription. The second assertion
uses the definition of the rescaled density. It is not
a calculation of a pole mass or an
$\overline{\mathrm{MS}}$ conversion.

\section{An integrated test with an internal current}\label{s:contact}

The following calculation distinguishes two questions.
Does the complete bare Wilson identity have a nonzero
limit through the contact? What coefficient occurs if
both currents are first put in the separate calibration
of the construction? The answer to the second question
involves a product of two factors.

Keep $i\ne j$. Write $\eta_V=-1,\eta_A=1$ and vary only
\[
  \delta_X\psi_i(x)=\chi(ax) M_X\psi_j(x),\qquad
  \delta_X\bpsi_j(x)=\eta_X\chi(ax)\bpsi_i(x)M_X.
\]
Let $W_{ij}$ and $H^X_{ij}$ denote the bare operators
\begin{align}
 W_{ij}(x)&=\bpsi_i(x)\gamma_5
       \left(8\psi_j(x)-\sum_{y\sim x}U_{xy}\psi_j(y)\right),
                 \nonumber\\
 H^V_{ij}&=(m_i^0-m_j^0) S^0_{ij},\qquad
 H^A_{ij}=(m_i^0+m_j^0)P^0_{ij}+W_{ij}.
 \label{eq:break}
\end{align}
For any spectator polynomial $F_a$ the finite identity is
\begin{equation}
 -\sum_{x,\mu}(\chi(ay)-\chi(ax))\,\omega_a(L^X_{ij,\mu}(x) F_a)
       +\sum_x\chi(ax)\omega_a(H^X_{ij}(x)F_a)
                     =\omega_a(\delta_X F_a).
 \label{eq:broken}
\end{equation}
Indeed differentiate the ordered Berezin integral.
The first-order Jacobian is one for these off-diagonal
variations. The diagonal part of the exponent gives
$-(4+m_i^0+\eta_X(4+m_j^0))\bpsi_i M_X\psi_j$ times
the test. The hopping terms give the difference of the
test values times \eqref{eq:link}. In the axial case
$\gamma_5 P^\pm+P^\pm\gamma_5=\gamma_5$ leaves the
additional neighbor sum. This yields \eqref{eq:break}
with the stated signs.

For a test supported away from the insertions,
Theorem~\ref{t:relative} and \eqref{eq:broken} imply
the weak, separated limits
\[
       \frac{z^V_{ij}}{a}H^V_{ij}\longrightarrow c_{ij}S_{ij},
 \qquad
       \frac{z^A_{ij}}{a}H^A_{ij}\longrightarrow b_{ij}P_{ij}.
\]
Here the arrows mean convergence after smooth smearing.
In particular the axial result is for the \emph{sum} in
\eqref{eq:break}. No vanishing of the unsubtracted
Wilson term has been used.

\subsection{The complete bare combination}

Let $x_0$ tend to the physical location $x_*$ and take
$\chi=1$ in a neighborhood of $x_*$ and zero near all
exterior marks $O_a$. For either $X=V$ or $A$ the
variation of the internal site current is
\begin{equation}
        \delta_X B^X_{ji,\nu}(x_0)
             =B^V_{jj,\nu}(x_0)-B^V_{ii,\nu}(x_0).
 \label{eq:cut}
\end{equation}
For the axial case use $\gamma_5\gamma_\nu\gamma_5
=-\gamma_\nu$. Thus an axial current inside an axial
rotation produces a vector current. This is the type of
test in \cite[Eq.~(2.3)]{della}, here with unequal masses
and the full Wilson breaking term.

Set $F_a=a^{-3}B^X_{ji,\nu}(x_0) O_a$ in \eqref{eq:broken}.
The right side is
\[
 R_a(O)=\omega_a\left(
       a^{-3}(B^V_{jj,\nu}-B^V_{ii,\nu})(x_0)\,O_a\right)
     \longrightarrow
       R(O)=S((J_{i,\nu}-J_{j,\nu})(x_*),O)
\]
by Theorem~\ref{t:main}. This proves convergence of
the full bare combination on the left through the
contact. Its value is fixed without prescribing a
continuum contact term. We have not taken limits of
its two summands separately.

\subsection{Normalizing the two factors first}

Put $\widehat X_{ij,\mu}=-z^X_{ij}L^X_{ij,\mu}$,
$\widehat H^X_{ij}=z^X_{ij}H^X_{ij}/a$ and
$\widehat B^X_{ji,\nu}=z^X_{ji}B^X_{ji,\nu}$.
Write $T^V=V,T^A=A$ for the target fields.
Use the abbreviation
\[
                  t^X_{ij}(a)=a^6 z^X_{ij}(a) z^X_{ji}(a).
\]
No unknown matrix element of the contact is used to
define these two factors. Both come from the individual
site calibrations. For fixed $X,i,j,\nu$ write the two readings as
\begin{align*}
 D_a(\chi;O)&=a^4\sum_{x,\mu} D_\mu^+\chi(ax)\,
          \omega_a(\widehat X_{ij,\mu}(x)
                   \widehat B^X_{ji,\nu}(x_0)O_a),\\
 I_a(\chi;O)&=a^4\sum_x\chi(ax)\,
          \omega_a(\widehat H^X_{ij}(x)
                   \widehat B^X_{ji,\nu}(x_0)O_a).
\end{align*}
The plus sign in $D_a$ accounts for the minus sign
in $\widehat X$. The derivative is supported away
from the insertions. Thus $D_a$ has the limit
\[
 D(\chi;O)=\sum_\mu\int\partial_\mu\chi(z)
      S(T^X_{ij,\mu}(z),T^X_{ji,\nu}(x_*),O)\dd^4z .
\]
This assertion uses a single link, since the internal
operator is a calibrated \emph{site} field.

\begin{prop}[Contact coefficient and subtraction]\label{p:term}
For these windows, at each sufficiently fine cutoff we have
\begin{equation}
                 D_a(\chi;O)+I_a(\chi;O)=t^X_{ij}(a) R_a(O).
 \label{eq:product}
\end{equation}
The unmodified left side converges to $R(O)$ for every
exterior list if and only if $t^X_{ij}(a)\to1$.
Without that extra limit the product prescription
\begin{equation}
 I^{\rm sub}(\chi;O)
    =\lim_{a\to0}\left\{I_a(\chi;O)+
                    (1-t^X_{ij}(a))R_a(O)\right\}
 \label{eq:sub}
\end{equation}
exists and obeys $D(\chi;O)+I^{\rm sub}(\chi;O)=R(O)$.
It agrees off the puncture with the smeared product
of the prescribed divergence field and internal current.
\end{prop}
\begin{proof}
Multiply the identity with $F_a=a^{-3}B^X_{ji,\nu}O_a$
by $t^X_{ij}$. The powers of $a$ and the two normalization
factors give \eqref{eq:product} exactly.
The limit of the subtracted expression is $R(O)-D(\chi;O)$.
Taking the difference of two windows cancels the subtraction
and puts the comparison back on a compact set avoiding the
puncture. There the separated divergence identity applies.
For necessity choose a fixed exterior test with $R(O)\ne0$.
Such a test exists by independence of the six currents and
reflected detection. Divide \eqref{eq:product} by the
convergent nonzero reading. Sufficiency follows immediately.
\end{proof}

The prescription is unique modulo a coefficient tending
to zero among additions of a scalar multiple of $R_a$
that require this particular Ward response. This also
follows by the detecting test. The occurrence of $R_a$
rather than $R$ inside \eqref{eq:sub} is essential if
$t^X_{ij}$ grows. A small discretization error multiplied
by an unbounded coefficient could change the answer.

There is a choice in \eqref{eq:sub}. A different finite
contact changes the integrated product while leaving
all separated correlations unchanged. We have specified
the product by requiring the Wilson variation
\eqref{eq:cut}. This is not a proof that $t^A_{ij}$
or $t^V_{ij}$ tends to one in the original calibration.
Nor does the result define products on unrestricted test
functions varying through the puncture. It concerns
the integrated experiments stated in this section.

\section{Scope of the result}
The integer charge law \eqref{eq:ward} has no subtraction
ambiguity because the diagonal lattice variation has no
breaking term. For a flavor change the result at
separated points is the equality of two discretizations
in the same prescribed units. At the specified contact
the full bare identity converges. For two separately
calibrated currents \eqref{eq:product} identifies the
remaining numerical test, and \eqref{eq:sub} gives a
Ward-normalized product on the stated windows.

The results use the estimates behind the archived
existence theorem. They neither rederive the entire
renormalization argument nor establish universality
among cutoff sequences. They do not address the singlet
axial anomaly, arbitrary quark masses, a mass gap or
confinement.

\appendix
\section{Formal statement and reproduction}\label{s:files}

The verification package \cite{code} uses Lean 4.32.0
and the archive and review revisions in the references.
The main application is
\begin{center}
  \code{ArithmeticWilson.Link.microscopic\_link}
\end{center}
in \code{WilsonLink.lean}. For every positive tolerance
and all sufficiently large reference parameters it
returns one witness in the review's acceptance
specification. It also supplies three additional predicates.
\begin{itemize}
\item \code{Relative} retains the raw Taylor label,
the terminal coefficient comparison on the spin
components and the weighted vanishing estimate.
It includes the upper bound on the point calibration.
\item \code{Tame} supplies the scale separation and
the bounded spectator estimates.
\item \code{CurrentMatch} gives \code{Tested} for
the explicit vector and axial links in all directions
and for all flavor pairs, at $(m,d)=(3,6)$ and
$(4,8)$. Here \code{Tested} states that $a^{-m}X$
differs from a calibrated horizon-$d$ insertion by
a term tending uniformly to zero in the specified
separated correlations. Its label can vary with
the cutoff.
\end{itemize}
The same witness carries the original mass, current,
stress, comparison and vacuum requirements. The
verification builds the extra estimates from the
archived sources. The public reference and solution
are kept separate. The proof uses the usual axioms
\code{propext}, \code{Classical.choice} and
\code{Quot.sound}.

The source generator retains hypotheses and intermediate
conclusions ordinarily discarded in the existence proof.
It gives new names to the resulting declarations. The
generator, input checks, build instructions, local
kernel and independent checker records are part of
the deposit. To identify the exact scope of the
software, inspect \code{RawData.lean}, \code{LinkUse.lean}
and \code{WilsonLink.lean}. The term \code{RawClose}
states a comparison with the tested Taylor label.
Identifying its zero-gauge spin coefficient with
the on-site blade, the finite symmetry projections,
the six-baryon normalization, the integrations and
the contact conclusions are analytical steps of
this paper. No numerical experiment is used for
existence of a continuum limit.

The finite checks include 864 seam-sensitive spin
reconstructions, 360 separate Ward tests, and 1,920
vector and axial tests with a current at the puncture
on a side-six four-torus. The last tests vary the
flavor pair, spin direction, seam placement and
exterior current. They use tagged coefficients of
the same lattice integral. An additional 5,760
rescalings check the sign and factor of the contact
subtraction. These checks do not estimate $t^X_{ij}(a)$
for the limiting construction.

\paragraph{Software and authorship.}
The versioned software record is \portal.
Its files are restricted. Requests for the verification
archive may be addressed to the author. OpenAI Codex
(GPT-6) assisted with the mathematical arguments, Lean
and Python code, the literature search and the preparation
of the manuscript. The text was primarily AI-generated.


\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}
\bibitem{archive}
OpenAI, \href{https://github.com/yang-mills-group/OpenAI-QCD-20261104/tree/53f81cafe5cb9cd18cd0d5b49b8364cce50a0fe7}{Massive six-flavor QCD, archived Lean submission},
4 November 2026, revision \code{53f81ca}.
See \src{Massive/Target/Statement}{Statement},
\src{Massive/Target/Physics}{Physics} and
\src{Plata/Massive}{interacting\_six}.
\bibitem{group}
Yang--Mills Group,
\href{https://github.com/yang-mills-group/QCD/blob/9b2971888b9d525431bdb398ae2cb3ac33bf28e5/docs/mass-current-normalization.md}{Mass and current normalization, supplementary check},
25 November 2026, revision \code{9b29718}.
See also the \href{https://github.com/yang-mills-group/QCD/blob/9b2971888b9d525431bdb398ae2cb3ac33bf28e5/checks/AcceptanceSpec.lean}{acceptance specification}.
\bibitem{boch}
M. Bochicchio, L. Maiani, G. Martinelli, G. Rossi and M. Testa,
\href{https://doi.org/10.1016/0550-3213(85)90290-1}{Chiral symmetry on the lattice with Wilson fermions},
Nucl. Phys. B \textbf{262}, 331--355 (1985).
\bibitem{aoki}
S. Aoki, O. B\"ar and S. R. Sharpe,
\href{https://arxiv.org/abs/0905.0804}{Vector and axial currents in Wilson chiral perturbation theory},
arXiv:0905.0804 (2009), Secs.~II--III.
\bibitem{della}
M. Della Morte, R. Hoffmann, F. Knechtli, R. Sommer
and U. Wolff,
\href{https://arxiv.org/abs/hep-lat/0505026}{Non-perturbative renormalization of the axial current with dynamical Wilson fermions},
JHEP \textbf{07}, 007 (2005).
\bibitem{precise}
M. Dalla Brida, T. Korzec, S. Sint and P. Vilaseca,
\href{https://arxiv.org/abs/1808.09236}{High precision renormalization of the flavour non-singlet Noether currents in lattice QCD with Wilson quarks},
arXiv:1808.09236 (2018).
\bibitem{charges}
L. Buttigan,
\href{https://hexagonmath.org/2612.03863v1}{From quark charges to bounds on the vector spectrum in six-flavor QCD},
Hexagon 2612.03863v1 (2026).
\bibitem{code}
L. Buttigan, Verification software for \emph{Wilson links and local
flavor currents in a six-flavor continuum limit}, version 1.0.0,
Zenodo (2026), \portal.
\end{thebibliography}
\end{document}